\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Equal visits are best: a proof of a patrol conjecture of Mellor, Glazebrook, Lin and Shone}
\author{Vamshi Jandhyala}
\date{1 December 2026 (version 2; version 1: 29 November 2026)\\[2pt] \small Preprint v2, \href{https://doi.org/10.5281/zenodo.24717922}{doi:10.5281/zenodo.24717922}; \texttt{github.com/jvvk/mathematics}, tag \texttt{patrol-equal-visits-v2}}

\begin{document}
\maketitle

\begin{abstract}
A patroller visits a location $m$ times per cycle of length $c$, searching it for times $x_1,\dots,x_m$ (total $s$)
and staying away for times $y_1,\dots,y_m$ in between. An attacker arrives at a uniformly random moment and is
detected at rate $\lambda$ while the patroller is present. Mellor, Glazebrook, Lin and Shone proved for $m=2$ that
equal search times and equal gaps minimise the attacker's expected undetected time, and conjectured the same for
every $m$, which would show that a patrol traversing one Hamiltonian cycle $m$ times is beaten by a simple cycle.
We prove the conjecture for every $m$, with uniqueness of the minimiser and the closed form
$\frac1\lambda+\frac1c\bigl[\frac{c-s}\lambda+\frac{(c-s)^2}{2m\tanh(\lambda s/2m)}\bigr]$ for the minimum. The
expected time is a quadratic form in the gaps whose kernel is the Green's function of $-u''+u$ on a circle; a
short interpolation argument computes $\mathbf 1^{\mathsf T}K^{-1}\mathbf 1$ as a sum of $\tanh$ terms, one per
search, and Cauchy--Schwarz and Jensen finish the proof.
\end{abstract}

\section{A question to try first}

A guard looks after a warehouse on a round that takes $c=6$ hours. Three hours of each round are spent inside
the warehouse, split into three visits, and the other three hours are spent elsewhere, split into three absences.
A thief arrives at a random moment and, while the guard is inside, is caught at rate $\lambda=1$ per hour. How
should the visits and absences be arranged so that the thief goes unnoticed for as short a time as possible?

Stop and try it before reading on. Equal visits of one hour and equal absences of one hour give an expected
undetected time of $2.0410$ hours. Lengthening one visit to two hours and shortening the others to half an hour
gives $2.1060$; keeping the visits equal but making the absences $2,\frac12,\frac12$ gives $2.1129$; and merging
everything into two equal visits and two equal absences gives $2.0904$. Equal is best in all of these, and the
theorem below says it is best among all arrangements, for any number of visits.

The question comes from Mellor, Glazebrook, Lin and Shone's study of robust patrol of dispersed locations
\cite{MGLS}. A patroller who follows the same Hamiltonian cycle $m$ times per period visits each location $m$
times. They proved (their Proposition~4.1 and Theorem~4.2) that for $m=2$ the patroller should make the two
visits to each location equally long, so that the double cycle is no better than a simple cycle, and conjectured
the same for every $m$ (their Conjecture~4.3). Mellor's thesis \cite{Mel} states a broader form (Conjecture~4.5,
for cycles that may repeat locations in any order), derives the expected time for general $m$ as a quadratic
expression in the gaps (Section~4.7.1), and shows that the equal pattern is a stationary point. We prove the
single-location statement in full, which settles Conjecture~4.3 of \cite{MGLS}; the broader thesis form, where
different locations may see different numbers of visits, is not addressed. Their $m=2$ proof minimises over the search times first and then over
the gaps. For $m\ge3$ the two sets of variables are coupled, and a different idea is needed. Chelst's analysis of
cyclic police patrol \cite{Ch} uses the same kind of renewal equations for arriving targets but explicitly sets
aside cycles that visit a region more than once.

\section{The result}

Fix one location with detection rate $\lambda>0$. Seen from that location, a periodic patrol of length $c$ is a
cyclic sequence $(x_1,y_1,\dots,x_m,y_m)$ of search times $x_j\ge0$ with $s=\sum x_j>0$ and away times $y_j\ge0$
with $Y=\sum y_j=c-s>0$. An attacker arrives at a uniformly random time of the cycle; while the patroller is
present, detection comes at rate $\lambda$. Let $T$ be the time from arrival to detection.

\begin{theorem}\label{thm:main}
\[
\mathbb E[T]\ \ge\ \frac1\lambda+\frac1c\Bigl[\frac Y\lambda+\frac{Y^2}{2m\tanh(\lambda s/2m)}\Bigr],
\]
with equality if and only if $x_j=s/m$ and $y_j=Y/m$ for every $j$.
\end{theorem}

\begin{corollary}[Conjecture 4.3 of \cite{MGLS}]\label{cor}
Suppose the patroller traverses one Hamiltonian cycle $m$ times per period, spending $x_{i1},\dots,x_{im}$ at
location $i$ on its $m$ visits, where every location has detection rate $\lambda_i>0$ and total search time
$0<s_i<c$. Replacing every visit to location $i$ by one of length $(x_{i1}+\dots+x_{im})/m$,
for every $i$ at once, weakly decreases the expected detection time at every location, strictly at every location
whose visits or gaps were not already equal. The new pattern is a simple cycle traversed $m$ times, so a simple
cycle does at least as well.
\end{corollary}

\begin{proof}[Proof of the corollary from Theorem~\ref{thm:main}]
Let $D$ be the travel time of the cycle and $s_i=\sum_jx_{ij}$. The period $c=\sum_is_i+mD$ and each $s_i$ are
unchanged. After the replacement, the time between two visits to $i$ is $D+\sum_{k\ne i}s_k/m=(c-s_i)/m$ for every
visit, so location $i$ sees equal searches and equal gaps and attains the bound of Theorem~\ref{thm:main}, which
depends only on $c$, $s_i$ and $\lambda_i$. \qedhere
\end{proof}

\section{The expected time as a quadratic form}

Let $F_j$ be the expected remaining time to detection for an attacker present when the $j$th search begins, and
$e_j=e^{-\lambda x_j}$, indices mod $m$. During the search the attacker survives with probability $e_j$, after
which come the gap $y_j$ and the next search:
\begin{equation}\label{eq:rec}
F_j=\frac{1-e_j}\lambda+e_j\,(y_j+F_{j+1}).
\end{equation}
An attacker arriving $r$ time units before the end of gap $j$ waits $r$ and then faces $F_{j+1}$; one arriving
$r$ before the end of search $j$ expects $(1-e^{-\lambda r})/\lambda+e^{-\lambda r}(y_j+F_{j+1})$. Integrating over
the cycle and using \eqref{eq:rec}, the search terms telescope ($\sum_j(y_j+F_{j+1}-F_j)=Y$) and
\begin{equation}\label{eq:ct}
c\,\mathbb E[T]=\frac c\lambda+\sum_j\Bigl(\frac{y_j^2}2+y_jF_{j+1}\Bigr).
\end{equation}
Unrolling \eqref{eq:rec} round the cycle, with $E=e^{-\lambda s}$,
\[
F_k=\frac1\lambda+\frac1{1-E}\sum_{i=0}^{m-1}y_{k+i}\,e^{-\lambda(x_k+\dots+x_{k+i})}.
\]
Now put $\theta=\lambda s$ and place gap $j$ at the point $p_j=\lambda(x_1+\dots+x_j)$ of a circle of
circumference $\theta$, so consecutive points are $d_j=\lambda x_j$ apart and $\sum_jd_j=\theta$. Write
$t_{jk}\in[0,\theta)$ for the arc from $p_j$ forward to $p_k$. Substituting into \eqref{eq:ct}, pairing the terms
$(j,k)$ and $(k,j)$, and using $\frac12+\frac E{1-E}=\frac{1+E}{2(1-E)}$ on the diagonal,
\begin{equation}\label{eq:quad}
\mathbb E[T]=\frac1\lambda+\frac1c\Bigl[\frac Y\lambda+\frac{e^{-\theta/2}}{1-E}\,y^{\mathsf T}Ky\Bigr],\qquad
K_{jk}=\cosh\bigl(\tfrac\theta2-t_{jk}\bigr).
\end{equation}
The quadratic dependence on the gaps is already in Mellor's thesis \cite[Section~4.7.1]{Mel}, written with
exponential weights; what is new here is its symmetric $\cosh$ form, which exposes the kernel below. In words: the
attacker's expected time is the presence term $1/\lambda$, plus the gaps themselves, plus a
quadratic interaction between every pair of gaps that decays with the search time separating them. $K$ is
symmetric because $\cosh(\theta/2-t)$ is unchanged under $t\mapsto\theta-t$. For $m=2$, \eqref{eq:quad} is
formula (10) of \cite{MGLS}.

\section{The kernel is a Green's function}

Let $G(t)=\cosh(\theta/2-t)/(2\sinh(\theta/2))$ for $t\in[0,\theta]$, extended with period $\theta$. It is
continuous, satisfies $G''=G$ away from multiples of $\theta$, and its slope jumps by $-1$ there
($G'(0^+)=-\frac12$, $G'(\theta^-)=\frac12$). So $G$ is the Green's function of $-u''+u$ on the circle, and
$K_{jk}=2\sinh(\theta/2)\,G(t_{jk})$. Its Fourier coefficients are proportional to $1/(1+(2\pi n/\theta)^2)>0$,
so $\sum_{j,k}w_jw_kG(t_{jk})=\sum_n\hat G(n)\,\bigl|\sum_jw_je^{2\pi inp_j/\theta}\bigr|^2>0$ for $w\ne0$
when the points are distinct (the frequencies $n=0,\dots,m-1$ already force $w=0$, by a Vandermonde determinant).
Thus $K$ is positive definite when all $x_j>0$. Hyperbolic interpolation of this kind, with sums of $\tanh$ terms
over the mesh, appears in Elhay's work on optimal quadrature in a first-order Sobolev norm \cite{El}; here the mesh
lives on a circle and the total weight of the gaps is fixed.

\begin{lemma}\label{lem:tanh}
If all $x_j>0$, then $\displaystyle\mathbf 1^{\mathsf T}K^{-1}\mathbf 1=\frac{\sum_j\tanh(d_j/2)}{\sinh(\theta/2)}$.
\end{lemma}

\begin{proof}
Let $f$ be the function on the circle equal to $1$ at every $p_j$ and satisfying $f''=f$ on each arc. On an arc of
length $d$, measured from its start, $f(u)=\cosh(u-d/2)/\cosh(d/2)$, so $f$ leaves an arc of length $d$ with slope
$\tanh(d/2)$ and enters one with slope $-\tanh(d/2)$ (Figure~\ref{fig:f}). At $p_j$, where the arc of length $d_j$
ends and the arc of length $d_{j+1}$ begins, the slope jumps by $-J_j$, $J_j=\tanh(d_j/2)+\tanh(d_{j+1}/2)$. The
function $h=\sum_jJ_jG(\cdot-p_j)-f$ is then continuous with continuous slope, and $h''=h$ on the whole circle,
so $h=Ae^t+Be^{-t}$ is $\theta$-periodic, hence $0$. At $p_k$ this reads $\sum_jJ_jG(t_{jk})=1$, that is,
$Kv=\mathbf 1$ with $v_j=J_j/(2\sinh(\theta/2))$. Summing, $\mathbf 1^{\mathsf T}K^{-1}\mathbf 1=\sum_jv_j=
\sum_j\tanh(d_j/2)/\sinh(\theta/2)$, since each $\tanh(d_j/2)$ appears in two of the $J$'s. \qedhere
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.6cm,y=2.6cm]
  \draw[->] (0,0.42) -- (6.4,0.42) node[right] {\small arc length};
  \draw[->] (0,0.42) -- (0,1.12);
  \draw[dashed,gray] (0,1) -- (6.1,1) node[right,black] {\small $1$};
  \draw[thick,blue,domain=0:2.4,samples=60] plot (\x,{cosh(\x-1.2)/cosh(1.2)});
  \draw[thick,blue,domain=2.4:3.4,samples=40] plot (\x,{cosh(\x-2.9)/cosh(0.5)});
  \draw[thick,blue,domain=3.4:6.0,samples=60] plot (\x,{cosh(\x-4.7)/cosh(1.3)});
  \foreach \p/\l in {0/p_3,2.4/p_1,3.4/p_2,6.0/p_3} {\fill (\p,1) circle (1.4pt); \node[above] at (\p,1) {\small $\l$};}
  \draw[<->] (0,0.47) -- node[below] {\small $d_1$} (2.4,0.47);
  \draw[<->] (2.4,0.47) -- node[below] {\small $d_2$} (3.4,0.47);
  \draw[<->] (3.4,0.47) -- node[below] {\small $d_3$} (6.0,0.47);
\end{tikzpicture}
\caption{The interpolant $f$ for $m=3$, drawn on the circle cut open at $p_3$. It equals $1$ at the gaps and dips
along each search arc; the kink at each point is the sum of the two neighbouring $\tanh(d/2)$. Short arcs give
small kinks, which is why $\mathbf 1^{\mathsf T}K^{-1}\mathbf 1$ is a sum of $\tanh(d_j/2)$.}
\label{fig:f}
\end{figure}

\section{Proof of Theorem~\ref{thm:main}}

First let all $x_j>0$. By Cauchy--Schwarz in the inner product given by $K$,
\[
Y^2=(\mathbf 1^{\mathsf T}y)^2=(\mathbf 1^{\mathsf T}K^{-1}Ky)^2\le(\mathbf 1^{\mathsf T}K^{-1}\mathbf 1)\,
(y^{\mathsf T}Ky),
\]
with equality if and only if $y$ is proportional to $K^{-1}\mathbf 1=v$. The function $d\mapsto\tanh(d/2)$ is
strictly concave on $[0,\infty)$, so by Jensen $\sum_j\tanh(d_j/2)\le m\tanh(\theta/2m)$, with equality if and only
if all $d_j=\theta/m$. With Lemma~\ref{lem:tanh} and $e^{-\theta/2}\sinh(\theta/2)/(1-e^{-\theta})=\frac12$,
\[
\frac{e^{-\theta/2}}{1-E}\,y^{\mathsf T}Ky\ \ge\ \frac{e^{-\theta/2}\sinh(\theta/2)}{1-E}\cdot
\frac{Y^2}{\sum_j\tanh(d_j/2)}\ \ge\ \frac{Y^2}{2m\tanh(\theta/2m)},
\]
which with \eqref{eq:quad} is the bound. Equality in Jensen forces equal $x_j$; then $v$ has equal entries by
symmetry, so equality in Cauchy--Schwarz forces equal $y_j$. Conversely, the equal pattern attains the bound.

If some $x_j=0$, gaps $j-1$ and $j$ sit at the same point of the circle and \eqref{eq:quad} depends only on
their sum, so the pattern is one with $m'<m$ distinct points and the argument above gives the bound with
$m'\tanh(\theta/2m')$ in place of $m\tanh(\theta/2m)$. Since $r\mapsto r\tanh(\theta/2r)$ is strictly increasing
for $r>0$ ($\tanh$ is strictly concave with $\tanh0=0$), this bound is strictly larger, so such patterns never
attain equality. \qedhere

\begin{remark}
The minimum depends on $(c,s,m)$ only through $c/m$ and $s/m$, as it must: the equal pattern is a simple cycle of
length $c/m$ repeated. The proof uses the Markov structure of the kernel: $G$ is the covariance of a stationary
periodic Ornstein--Uhlenbeck process, which is why $K^{-1}\mathbf 1$ is local, with each entry depending only on the
two neighbouring arcs.
\end{remark}

\section*{Verification and AI use}

\texttt{verify/certificate.py} evaluates $\mathbb E[T]$ from the recursion \eqref{eq:rec} and a direct integration
over the cycle, with no use of the structure above, and checks at 50 digits on random patterns with
$m\le8$ that it equals \eqref{eq:quad}, that Lemma~\ref{lem:tanh} holds, that the bound of
Theorem~\ref{thm:main} holds, and the worked example; it also checks \eqref{eq:quad} against formula (10) of
\cite{MGLS} for $m=2$. \texttt{verify/independent\_check.py} rechecks the theorem by its own route, including
exact rational checks of the bound on 227\,800 patterns, the Green's function identity, and constrained
numerical minimisation.
Version 2 adds a Lean~4 formalisation of Theorem~\ref{thm:main} (folder \texttt{lean/}), complete as stated, with
$F_j$ defined by \eqref{eq:rec} and $\mathbb E[T]$ by the integral over the cycle described above (the probabilistic
model is taken as these definitions). It applies Cauchy--Schwarz and Jensen to the recursion directly, so
\eqref{eq:quad}, the kernel and Lemma~\ref{lem:tanh} are not formalised; nor is the bookkeeping of the corollary's
proof. The mathematics is unchanged from version 1. The proof was found by Claude (Anthropic), which also wrote the certificate and the Lean formalisation;
Codex (OpenAI) searched for prior work, checked the proof independently and wrote the independent check. The
author takes responsibility for the content.

\end{document}